\documentclass{amsart}
\usepackage{amssymb}
\usepackage{microtype}
\usepackage[bookmarksnumbered,hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{pdfauthor={Zhichen Zhou},
  pdftitle={Arithmetic progressions in fractal sets and Gowers uniformity}}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{observation}[lemma]{Observation}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newtheorem{example}[lemma]{Example}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\eps}{\varepsilon}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}
\newcommand{\dx}{\,dx}
\newcommand{\dt}{\,dt}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\U}[2]{\norm{#1}_{U^{#2}}}
\newcommand{\dimH}{\dim_{\mathrm H}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Arithmetic progressions in fractal sets]{Arithmetic progressions in fractal sets\\ and Gowers uniformity}
\author{Zhichen Zhou}
\address{Department of Mathematics, Stockholm University}
\email{zhichen.zhou@math.su.se}
\date{\today}
\begin{document}
\begin{abstract}
For integers $s\ge2$ we prove that the positive common differences of
$(s+1)$-term arithmetic progressions in the support of a probability
measure on $[0,1]$ have positive $(1-s\eps/\sigma)$-dimensional
Hausdorff measure if the Frostman exponent is $1-\eps$, the dyadic
increments decay in $U^s$ at rate $2^{-\sigma n}$ with $\sigma>0$,
and $\eps$ is sufficiently small for the fixed bounds.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:main}

\subsection{Background}
Many arithmetic progressions in a compact set $E\subset[0,1]$ can
share a common difference. Counting progressions alone need not tell
us how many distinct differences occur. We bound the Hausdorff
dimension of the set of differences from below. The bound can be
close to one even when $E$ has Lebesgue measure zero.

\begin{definition}[Common differences]\label{def:stepset}
Let $E\subset[0,1]$ be compact and let $k\ge2$ be an integer. A
$k$-term arithmetic progression in $E$ with positive step $t$ consists
of points $x+jt\in E$ for $j=0,\ldots,k-1$. Write
\[
 D_k(E)=\{t>0:\exists x\in\R\ \text{such that }x+jt\in E
                    \text{ for }j=0,\ldots,k-1\}.
\]
For each $m\ge1$ the steps $t\ge1/m$ form a compact set, since
they are the projection onto the $t$-axis of the closed set of such
pairs $(x,t)$ in $[0,1]^2$. Thus $D_k(E)$ is Borel.
We use $|\cdot|$ for Lebesgue measure, $\HH^q$ for $q$-dimensional
Hausdorff measure and $\dimH$ for Hausdorff dimension.
\end{definition}

Let $f$ be a continuous probability density of compact support on $\R$.
The integral $\int f(x)f(x+t)f(x+2t)\dx$ counts triples with step
$t$, weighted by $f$. For a singular measure we compare these counts
at consecutive smoothing scales. The comparison for $s+1$ terms
uses the Gowers norm of order $s$.

\begin{definition}[Gowers uniformity]\label{def:steps}
For $g\in C_c(\R;\mathbb C)$ and $h\in\R$ set
$\delta_hg(x)=g(x)\overline{g(x+h)}$. Define
\[
 \U g1=\left|\int_\R g(x)\dx\right|,\qquad
 \U g{s+1}^{2^{s+1}}=\int_\R\U{\delta_hg}s^{2^s}\dd h
 \quad(s\ge1).
\]
All orders are positive integers. Integrals without a specified measure use
Lebesgue measure. Write $\e(u)=e^{2\pi i u}$ and
$\widehat\mu(\xi)=\int \e(-\xi x)\dd\mu(x)$ for a finite measure on
$\R$. For an integrable function $g$, write $\widehat g$ for the
Fourier transform of $g(x)\dx$.
\end{definition}

We impose the uniformity bound on the change in the smoothed density
when the smoothing radius is halved.

\begin{definition}[Dyadic increments]\label{def:dyadic}
Fix a continuous function $\phi:\R\to[0,\infty)$ supported on
$[-1/4,1/4]$ with $\int\phi=1$. For a finite signed measure $\mu$
on $\R$ define
\[
 \phi_n(x)=2^n\phi(2^nx),\quad
 f_n(x)=(\phi_n*\mu)(x)=\int\phi_n(x-y)\dd\mu(y)
 \quad(n\ge0).
\]
The $n$th dyadic increment is $\Delta_n\mu=f_n-f_{n-1}$ for $n\ge1$.
We regard a probability measure $\mu$ on $[0,1]$ as a Borel measure
on $\R$ giving zero mass to $\R\setminus[0,1]$. Fix $A,B\ge1$,
$0\le\eps<1$, $\sigma>0$ and an integer $s\ge1$. The Frostman and uniformity
bounds are
\begin{align}
 \mu(I)&\le A|I|^{1-\eps}
   &&\text{for every bounded interval }I,\tag{F}\label{F}\\
 \U{\Delta_n\mu}{s}&\le B\,2^{-\sigma n}
   &&\text{for every }n\ge1.\tag{$\mathrm G_s$}\label{G}
\end{align}
\end{definition}

\subsection{Main results}
The bound \eqref{F} limits the concentration of $\mu$ in space.
The bound \eqref{G} limits the variation of the progression count
across scales. We fix both constants before choosing $\eps$.
We write $X\lesssim Y$ if $X\le C Y$ for a constant $C$
independent of the variables being estimated. Subscripts indicate
allowed parameter dependence.

\begin{theorem}[Common differences]\label{thm:positive}
Fix an integer $s\ge2$, constants $A,B\ge1$ and $\sigma>0$.
There exists $\eps_0=\eps_0(s,A,B,\sigma,\phi)>0$ such that the
following holds for $0\le\eps\le\eps_0$. If a compact set
$E\subset[0,1]$ supports a probability measure $\mu$ satisfying
\eqref{F} and \eqref{G}, then
\[
 q=1-\frac{s\eps}{\sigma}\ge\tfrac12,\qquad
 \HH^q(D_{s+1}(E))>0,\qquad \dimH D_{s+1}(E)\ge q.
\]
In particular, $E$ contains a nonconstant $(s+1)$-term arithmetic
progression.
\end{theorem}

We defer the proof to Section~\ref{sec:mass}, page~\pageref{proof:positive}.

For $0<\sigma<2^{-s}$ the length $s+1$ is optimal. Even a step set
of dimension one can have Lebesgue measure zero.

\begin{theorem}[Sharpness in length]\label{thm:sharp}
Fix an integer $s\ge2$ and $0<\sigma<2^{-s}$. There exist $A,B\ge1$
such that for every $0<\eps<1$ some probability measure $\mu$ on
$[0,1]$ satisfies \eqref{F} and \eqref{G} and its support $E$ satisfies
\[
 D_{s+2}(E)=\varnothing,\qquad
 |D_{s+1}(E)|=0,\qquad \dimH D_{s+1}(E)=1.
\]
Moreover, $|\widehat\mu(\xi)|\lesssim_{\mu,\beta}(1+|\xi|)^{-\beta/2}$
for every $0<\beta<1$ and $\xi\in\R$.
\end{theorem}

We defer the proof to Section~\ref{sec:choice}, page~\pageref{proof:sharp}.

The proof of Theorem~\ref{thm:positive} constructs a measure on
signed steps. The short-interval estimate in Lemma~\ref{lem:local}
also gives the full dimension assertion in Theorem~\ref{thm:sharp}.

\begin{remark}[Formal verification]\label{note:lean}
Lean verifies Theorem~\ref{thm:positive} as
\texttt{GU.paper\_theorem} with $k=s+1$. The increment indexed by
$n\ge0$ in Lean is $\Delta_{n+1}\mu$. The real cube integral suffices
because every increment is real. The closed intervals of positive
length used in Lean suffice for \eqref{F} by enclosing any bounded
interval in closed intervals of lengths decreasing to its length.
The formalisation does not cover Theorem~\ref{thm:sharp},
Corollary~\ref{cor:triples} or Sections~\ref{sec:phases}--\ref{sec:rate}.
\end{remark}

\subsection{Consequences and related work}
Positive Hausdorff measure controls every interval cover of the
step set. Positive Lebesgue measure of the original set gives a
stronger conclusion.

\begin{observation}[Covering the steps]\label{note:cover}
Under the hypotheses of Theorem~\ref{thm:positive}, there exists $c>0$
such that every countable interval cover $(I_j)$ of $D_{s+1}(E)$
satisfies $\sum_j |I_j|^q\ge c$.
\end{observation}

\begin{proof}
If the infimum of the sums over all covers were zero, covers with $\sum_j|I_j|^q<1/m$ would have
mesh at most $m^{-1/q}$ since $q>0$. Letting $m\to\infty$ would give
$\HH^q(D_{s+1}(E))=0$, contrary to Theorem~\ref{thm:positive}.
\end{proof}

For sets of positive measure, the starting points alone suffice
to detect every small step.

\begin{example}[Sets of positive measure]\label{ex:positive}
One has $D_3([0,1])=(0,1/2]$. More generally, if a compact set
$E\subset[0,1]$ has positive Lebesgue measure, then for each integer
$k\ge2$ the set $D_k(E)$ contains all sufficiently small positive steps.
\end{example}

\begin{proof}
For $0<t\le1/2$, the points $0,t,2t$ lie in $[0,1]$.
Conversely the endpoints of any triple in $[0,1]$ are at distance
$2t\le1$. For general $E$ and fixed $k$, the possible starting points
form $\bigcap_{j=0}^{k-1}(E-jt)$. The complement in $E$ has measure
at most
\[
 \sum_{j=1}^{k-1}\norm{\mathbf1_E(\cdot+jt)-\mathbf1_E}_1
 \longrightarrow0\qquad(t\to0)
\]
by continuity of translations in $L^1(\R)$. If $|E|>0$, the
intersection therefore has positive measure for all small $t>0$.
\end{proof}

For triples in a null set, the order-two bound can be tested by
ordinary Fourier analysis.

\begin{observation}[Uniformity of order two]\label{note:order}
For $g\in C_c(\R;\mathbb C)$ one has
$\U g2=\norm{\widehat g}_4$.
\end{observation}

\begin{proof}
Put $\widetilde g(x)=\overline{g(-x)}$. The integral of
$\delta_hg$ equals $(g*\widetilde g)(-h)$. The recursion and
Plancherel's theorem for the compactly supported continuous function
$g*\widetilde g$ give
\[
 \U g2^4=\norm{g*\widetilde g}_2^2
 =\norm{|\widehat g|^2}_2^2=\norm{\widehat g}_4^4.\qedhere
\]
\end{proof}

A pointwise Fourier bound now gives a quantitative estimate for
the set of common differences.

\begin{corollary}[Three-term progressions]\label{cor:triples}
Fix $A,C\ge1$ and $0<\beta\le1$. Suppose a compact set
$E\subset[0,1]$ supports a probability measure $\mu$ satisfying
\eqref{F} and
\[
 |\widehat\mu(\xi)|\le C(1+|\xi|)^{-\beta/2}\qquad(\xi\in\R).
\]
For $\eps$ sufficiently small in terms of $A,C,\beta$ and $\phi$,
\[
 \HH^{\,1-16\eps/\beta}(D_3(E))>0.
\]
\end{corollary}

\begin{proof}
For $\eps\le\beta/2$, Example~\ref{ex:three} gives \eqref{G}
with $s=2$, $\sigma=\beta/8$ and a constant $B\ge1$ depending only
on $A,C,\phi$. Choose $\eps$ also below the threshold in
Theorem~\ref{thm:positive} for these parameters. Substituting
$2/(\beta/8)=16/\beta$ into the exponent $q$ proves the claim.
\end{proof}

The comparison with earlier results depends on which Fourier
bound is available.

\begin{remark}[Existence and step sizes]\label{note:triples}
\L aba and Pramanik~\cite[Theorem~1.2]{LP} proved existence of triples
for Frostman exponents sufficiently close to one and decay of the
Fourier coefficients at integer frequencies with $\beta>2/3$.
Krause and de Orellana~\cite[Theorem~1.10]{KO} allow any positive
decay exponent on the real line and treat rational coefficients.
Carnovale and Senger~\cite[Theorem~1.2]{CS} give Hausdorff measure
estimates for step lengths under a Fourier integrability hypothesis.
Corollary~\ref{cor:triples} gives positivity at the explicit exponent
$1-16\eps/\beta$ under a pointwise decay bound.
\end{remark}

For longer progressions the comparison of consecutive scales
uses higher orders of uniformity.

\begin{remark}[Longer progressions]\label{note:longer}
In the argument of Gowers~\cite{Go}, repeated applications of
Cauchy--Schwarz relate progression counts to uniformity norms.
Carnovale~\cite[Proposition~1.4 and \S2]{C} deduces bounds for smoothed
increments in these norms from higher-order Fourier decay.
We assume \eqref{G} directly. In Lemma~\ref{lem:vn} we retain the
factor $\e(\xi t)$ at every frequency $\xi$. The estimate at $\xi=0$
controls the total mass. The estimate uniform in $\xi$ controls
the mass of steps in short intervals by Fourier inversion.
\end{remark}

Both the constants in the hypotheses and the rate $\sigma$ matter.

\begin{remark}[Limits of the hypotheses]\label{note:limits}
Shmerkin~\cite[Theorem~B]{S} constructed a set on the circle of
Hausdorff and Fourier dimension one without triples. The constants
in the dimension estimates may depend on the exponent.
Carnovale~\cite{H} announced examples with large Fourier dimension
and no four-term progressions. Theorem~\ref{thm:sharp} keeps $A,B$
fixed as $\eps$ decreases. In the opposite range $\sigma>2^{-s}$,
Theorem~\ref{prop:fast} gives an $L^2$ density and hence all small
positive steps for each fixed length.
\end{remark}

\medskip
\noindent\textit{AI disclosure.}
ChatGPT and Codex generated the manuscript and verification materials. \par\smallskip\noindent\textit{Scope of the Lean proofs.} Lean~4.21 checks Theorem~\ref{thm:positive} and all nine prerequisite blocks. The proof of \texttt{AP.positive} uses \texttt{GU.paper\_theorem}. Lean also checks the Borel assertion in Definition~1.1 and the statements of Lemmas~2.1, 2.3 and 3.1--3.3 separately. The original proof uses powered cube estimates and eventual mass bounds, so its dependencies differ from the paper's. The remaining results, including the sharpness theorem, have no Lean proofs in this release. The proofs use only propositional extensionality, choice and quotient soundness.

\section{Counting progressions}\label{sec:counts}

For a fixed length $s+1$, the total weight of progressions may
stay positive as the smoothing radius tends to zero even if the
steps concentrate at zero. We therefore estimate the change in
the weighted count at every frequency of the step variable.
After one application of Cauchy--Schwarz, the character depends
only on the difference between two steps. Taking absolute values
then removes the frequency from the remaining progression count.

\begin{lemma}[Weighted von Neumann inequality]\label{lem:vn}
Let $s\ge1$ be an integer and $a_1,\ldots,a_s$ distinct nonzero
integers. Let $f,g_1,\ldots,g_s$ be real continuous functions
supported on $[-2,2]$ with $\norm{g_j}_\infty\le M$. For $s\ge2$
and $\xi\in\R$ one has
\[
 \left|\iint \e(\xi t)f(x)\prod_{j=1}^s g_j(x+a_jt)\dx\dt\right|
 \le C_s M^s\U f s .
\]
For $s=1$ the bound holds at $\xi=0$.
\end{lemma}

\begin{proof}
Write $T$ for the integral. We prove the asserted bound by induction
on $s$, uniformly in the slopes. On the support of the integrand,
$|x|\le2$ and $|a_1t|\le4$, so $|t|\le4$. In particular all changes
of order below involve absolutely integrable functions.

For $s=1$ and $\xi=0$, substitute $y=x+a_1t$ for $t$. Then
\[
 |T|=|a_1|^{-1}\left|\int f\right|\left|\int g_1\right|
 \le 4M\U f1.
\]
Suppose $s\ge2$ and the bound holds for $s-1$ slopes at frequency
zero. To remove $g_s$, substitute $y=x+a_st$ for $x$ and apply
Cauchy--Schwarz in $y$. Since $\norm{g_s}_2^2\le4M^2$,
\[
 |T|^2\le4M^2\int\left|\int \e(\xi t)f(y-a_st)
       \prod_{j=1}^{s-1}g_j(y+(a_j-a_s)t)\dt\right|^2\dd y .
\]
Expand the square using $t$ and $t+u$ as the two step variables.
The product of the characters is $\e(-\xi u)$. Returning to
$x=y-a_st$ gives $|T|^2\le4M^2\int |T_u|\dd u$, where
\[
 T_u=\iint \delta_{-a_su}f(x)
       \prod_{j=1}^{s-1}\delta_{(a_j-a_s)u}g_j(x+a_jt)\dx\dt .
\]
The slopes $a_1,\ldots,a_{s-1}$ remain distinct and nonzero.
Each difference is supported in $[-2,2]$, and the differences of the
$g_j$ are bounded by $M^2$. The induction hypothesis therefore gives
\[
 |T_u|\le C_{s-1}M^{2(s-1)}\U{\delta_{-a_su}f}{s-1}.
\]
The first factor in $T_u$ vanishes for $|u|>4$ since $|a_s|\ge1$.
Set $p=2^{s-1}$. Applying H\"older's inequality to $|T_u|$ and $1$
on $[-4,4]$ and then substituting $h=-a_su$ yields
\begin{align*}
 |T|^{2p}
 &\le 4^p M^{2p}8^{p-1}\int |T_u|^p\dd u\\
 &\lesssim_s M^{2sp}|a_s|^{-1}\int\U{\delta_h f}{s-1}^p\dd h
 \le M^{2sp}\U f s^{2p}.
\end{align*}
Taking the $2p$th root proves the bound for every $\xi$.
\end{proof}

To apply the estimate at each scale, we group progressions by their step.

\begin{definition}[Step densities]\label{def:density}
For $s\ge2$ and a probability measure $\mu$ on $[0,1]$ set
\[
 V_n(t)=\int\prod_{j=0}^s f_n(x+jt)\dx,\qquad
 M_n=\int V_n(t)\dt \qquad(n\ge0).
\]
We call $V_n$ the step density and $M_n$ its total mass.
For the parameters of \eqref{F} write $H=A\norm{\phi}_\infty$
and $\gamma=s\eps$.
\end{definition}

At a fixed scale, \eqref{F} bounds $V_n$. Between scales,
\eqref{G} controls the change in $\widehat V_n$.

\begin{lemma}[Density and Fourier bounds]\label{lem:tail}
Assume \eqref{F}, \eqref{G} and $\gamma\le\sigma/2$. Then
\begin{equation}\label{eq:size}
 \norm{f_n}_\infty\le H2^{\eps n},\qquad
 \norm{V_n}_\infty\le H^s2^{\gamma n},
\end{equation}
\begin{equation}\label{eq:tail}
 \sup_{\xi\in\R}|\widehat V_m(\xi)-\widehat V_n(\xi)|
 \le C\,2^{-(\sigma-\gamma)n}\qquad(m\ge n),
\end{equation}
where $C$ depends only on $s,A,B,\sigma,\phi$. In particular $M_n$ converges.
\end{lemma}

\begin{proof}
We first bound the densities in \eqref{eq:size}. The support and
normalisation of $\phi_n$ imply that $f_n$ is nonnegative, supported
in $[-2,2]$ and has integral one by Fubini's theorem. Continuity of
$\phi_n$ and dominated convergence give continuity of $f_n$ and then
of $V_n$. The factors at $j=0,1$ imply $V_n(t)=0$ for $|t|>4$.
By \eqref{F},
\[
 f_n(x)\le 2^n\norm\phi_\infty
 \mu([x-2^{-n-1},x+2^{-n-1}])\le H2^{\eps n}.
\]
In $V_n$ bound the $s$ factors with $j\ge1$ by this supremum
and integrate $f_n(x)$. This gives $\norm{V_n}_\infty\le H^s2^{\gamma n}$.

For \eqref{eq:tail}, replace the factors of $V_{l-1}$ by those of
$V_l$ in increasing order of $i=0,\ldots,s$, where $l\ge1$.
In the $i$th difference set $y=x+it$. The distinguished factor is
$\Delta_l\mu(y)$ and the others are $f_l(y+(j-i)t)$ for $j<i$ and
$f_{l-1}(y+(j-i)t)$ for $j>i$. The $s$ slopes $j-i$ are distinct
nonzero integers. All unchanged factors are bounded by $H2^{\eps l}$.
Applying Lemma~\ref{lem:vn} at frequency $-\xi$ and using \eqref{G}
for the distinguished factor gives
\[
 |\widehat V_l(\xi)-\widehat V_{l-1}(\xi)|
 \le (s+1)C_s BH^s 2^{-(\sigma-\gamma)l}.
\]
Sum from $l=n+1$ to $m$. Since $\sigma-\gamma\ge\sigma/2$, the
geometric series gives \eqref{eq:tail} with
$C=(s+1)C_s BH^s/(1-2^{-\sigma/2})$. At $\xi=0$ we obtain the
Cauchy criterion for $M_n=\widehat V_n(0)$.
\end{proof}

\section{Positive mass and Hausdorff measure}\label{sec:mass}

At frequency zero, Lemma~\ref{lem:tail} gives convergence of $M_n$.
To prove that the limit is positive, we study $f_n$ near a point
where it attains its maximum. If too few progressions survive at a
finer scale, the maximum must increase by a fixed amount. The Frostman
bound limits how often this can happen on the scales we choose.

\begin{lemma}[Growth of the maximum]\label{lem:max}
Let $k=s+1$, $L_n=\norm{f_n}_\infty$ and $\delta=1/(32k)$.
For each $n\ge0$ there are an integer $N_n>n$ and $c_n>0$,
depending only on $n,k,\phi$, such that for every probability
measure $\mu$ on $[0,1]$ and every $m\ge N_n$,
\[
 M_m\ge c_n\quad\text{or}\quad L_m>L_n+\delta .
\]
\end{lemma}

\begin{proof}
Fix $n$. We prove that $L_m\le L_n+\delta$ forces a uniform
lower bound for $V_m(t)$ on a small interval about zero.
Choose $z$ with $f_n(z)=L_n$. Since $f_n$ has integral one and
support in $[-2,2]$, we have $L_n\ge1/4$.

By uniform continuity choose $r_n>0$ such that
$|\phi_n(u)-\phi_n(v)|\le\delta$ whenever $|u-v|\le r_n$.
Choose $\eta_n>0$ and $N_n>n$ so that
$k\eta_n+2^{-N_n}/4\le r_n$. For $m\ge N_n$, $|t|\le\eta_n$
and $0\le j<k$, Fubini's theorem and $v=x+jt-y$ give
\begin{align*}
 \int\phi_n(z-x) f_m(x+jt)\dx
 &=\iint\phi_n(z-y+jt-v)\phi_m(v)\dd v\dd\mu(y)\\
 &\ge f_n(z)-\delta=L_n-\delta .
\end{align*}
Indeed, $|jt-v|\le r_n$ on the support of $\phi_m$, and both
averaging measures have mass one.

Suppose $L_m\le L:=L_n+\delta$. Set $b_j=f_m(x+jt)$.
Since $0\le b_j/L\le1$, telescoping gives
\[
 1-\prod_{j=0}^{k-1}\frac{b_j}L
 =\sum_{j=0}^{k-1}\left(1-\frac{b_j}L\right)
       \prod_{i<j}\frac{b_i}L
 \le\sum_{j=0}^{k-1}\left(1-\frac{b_j}L\right).
\]
Multiply by $L^k$ and integrate against $\phi_n(z-x)\dx$.
Each deficit $L-b_j$ has average at most $2\delta$. Thus
\[
 \norm{\phi_n}_\infty V_m(t)
 \ge L^{k-1}(L-2k\delta)\ge 4^{1-k}/8 .
\]
Integration over $[-\eta_n,\eta_n]$ gives
$M_m\ge c_n:=2\eta_n4^{1-k}/(8\norm{\phi_n}_\infty)$.
The choices of $\eta_n,N_n,c_n$ are independent of $\mu$.
\end{proof}

We choose finitely many scales before choosing $\eps$. The upper
bound in \eqref{eq:size} will then rule out growth at every scale.

\begin{lemma}[Positive mass]\label{lem:positive}
Fix $s\ge2$, $A,B\ge1$ and $\sigma>0$. There exists
$0<\eps_0\le\min\{1/2,\sigma/(2s)\}$ depending only on
$s,A,B,\sigma,\phi$ such that every probability measure on $[0,1]$
satisfying \eqref{F} and \eqref{G} with $0\le\eps\le\eps_0$ has
$\lim_{n\to\infty}M_n>0$.
\end{lemma}

\begin{proof}
We seek a scale at which $M_n$ exceeds the largest possible
subsequent loss in \eqref{eq:tail}. Use the constants from
Lemma~\ref{lem:max} and the constant $C$ in \eqref{eq:tail},
which is independent of $\eps$ for $\gamma\le\sigma/2$.
Choose an integer $J$ with $1/4+J\delta>2H$. Starting with $n_0=0$,
choose $n_{i+1}\ge N_{n_i}$ for $0\le i<J$ so large that
$C2^{-\sigma n_{i+1}/2}<c_{n_i}$. Set
\[
 \eps_0=\min\{1/2,\ \sigma/(2s),\ 1/(1+n_J)\}.
\]
For $\eps\le\eps_0$, we have $\gamma\le\sigma/2$ and
$L_{n_J}\le H2^{\eps n_J}\le2H$ by \eqref{eq:size}.
If $M_{n_{i+1}}<c_{n_i}$ for every $i<J$, then Lemma~\ref{lem:max}
gives $L_{n_J}>L_0+J\delta\ge1/4+J\delta>2H$.
Hence some $i<J$ satisfies $M_{n_{i+1}}\ge c_{n_i}$.
Applying \eqref{eq:tail} at $\xi=0$ and letting $m\to\infty$ gives
\[
 \lim_{m\to\infty}M_m\ge c_{n_i}-C2^{-\sigma n_{i+1}/2}>0.\qedhere
\]
\end{proof}

We now use the bounds at all frequencies to control how much of
this positive mass can lie in a short interval.

\begin{lemma}[Concentration of steps]\label{lem:local}
Let $B(z,r)=(z-r,z+r)$. Assume \eqref{F}, \eqref{G} and
$\gamma=s\eps\le\sigma/2$. Every weak subsequential limit $\nu$ of $V_m(t)\dt$ satisfies
\[
 \nu(B(z,r))\lesssim r^{1-\gamma/\sigma}\qquad(z\in\R,\ 0<r\le1).
\]
\end{lemma}

\begin{proof}
Fix a subsequence along which $V_m(t)\dt$ converges weakly to $\nu$.
For $0<r\le1$ majorise the indicator of $B(z,r)$ by
$w_{z,r}(t)=w((t-z)/r)$, where $w\in C_c^\infty(\R)$ is nonnegative
and $w\ge1$ on $[-1,1]$. The Fourier transform is
$r\e(-z\xi)\widehat w(r\xi)$, so $\norm{\widehat w_{z,r}}_1
=\norm{\widehat w}_1$. For each fixed $n$ and $m\ge n$, Fourier
inversion for $w_{z,r}$ and Fubini's theorem give
\[
 \left|\int w_{z,r}(V_m-V_n)\dt\right|
 \le\norm{\widehat w}_1
       \sup_\xi|\widehat V_m(\xi)-\widehat V_n(\xi)|.
\]
The remaining integral against $V_n$ is at most
$r\norm w_1\norm{V_n}_\infty$. Using \eqref{eq:size} and
\eqref{eq:tail} and passing to the chosen subsequence yields
\begin{equation}\label{eq:ball}
 \nu(B(z,r))\le\int w_{z,r}\dd\nu
 \le r\norm w_1H^s2^{\gamma n}+C\norm{\widehat w}_1\,2^{-(\sigma-\gamma)n}.
\end{equation}
Choose $n=\lceil\sigma^{-1}\log_2(1/r)\rceil$. Then
$2^{-\sigma n}\le r$ and $2^{\gamma n}\le2^\gamma r^{-\gamma/\sigma}$.
Both terms in \eqref{eq:ball} are bounded by a constant times
$r^{1-\gamma/\sigma}$ uniformly in $z,r$ and the subsequence.
\end{proof}

The interval estimate controls concentration. Compactness now
identifies the limiting steps with progressions in $E$.

\begin{proof}[Proof of Theorem~\ref{thm:positive}]\phantomsection\label{proof:positive}
Let $k=s+1$ and choose $\eps_0$ as in Lemma~\ref{lem:positive}.
For $0\le\eps\le\eps_0$ we have $\gamma=s\eps\le\sigma/2$, so
$q=1-\gamma/\sigma\ge1/2$. We construct a nonzero measure satisfying
the ball estimate of Lemma~\ref{lem:local} and locate its support.

The measures $V_m(t)\dt$ are supported on $[-4,4]$ and their total
masses converge to a positive number by Lemma~\ref{lem:positive}.
Weak compactness of bounded positive measures on this compact
interval gives a weakly convergent subsequence. Testing against $1$
shows that the limit $\nu$ has positive mass.

Fix $t\in\supp\nu$. For each $i\ge1$, the open interval $B(t,1/i)$
has positive $\nu$-mass. The lower bound for open sets under weak
convergence gives increasing subsequence indices $m_i$ and
$t_i\in B(t,1/i)$ with $V_{m_i}(t_i)>0$. The integrand defining
$V_{m_i}$ is nonnegative. Hence some $x_i\in[-2,2]$ satisfies
$f_{m_i}(x_i+jt_i)>0$ for every $0\le j<k$. By the support of
$\phi_{m_i}$ and $\mu(E^c)=0$,
\[
 \dist(x_i+jt_i,E)\le 2^{-m_i}/4 \qquad(0\le j<k).
\]
Pass to a subsequence with $x_i\to x$. Since $E$ is closed and
$t_i\to t$, each $x+jt$ lies in $E$. If $t>0$ then $t\in D_k(E)$.
If $t<0$, reversing the order gives $-t\in D_k(E)$. Consequently
\[
 \supp\nu\subset D_k(E)\cup(-D_k(E))\cup\{0\}.
\]

By Lemma~\ref{lem:local}, $\nu(B(z,r))\le C r^q$ for $0<r\le1$.
Every countable cover of $\supp\nu$ by such balls satisfies
$C\sum_i r_i^q\ge\nu(\R)>0$. Any set of positive diameter $d<1/2$
lies in a ball of radius $2d$, and singletons have zero $\nu$-mass
by the ball bound. Thus $\HH^q(\supp\nu)>0$.
Reflection preserves $\HH^q$, while $\HH^q(\{0\})=0$ since $q>0$.
Subadditivity gives $\HH^q(D_k(E))>0$. Hence $D_k(E)$ has dimension
at least $q$ and contains a positive step, as required.
\end{proof}

\section{Polynomial phases}\label{sec:phases}

To exclude $(s+2)$-term progressions in Theorem~\ref{thm:sharp},
we restrict the values of a polynomial along each progression.
The forward difference of step $t$ sends a polynomial $P(x)$ to
$P(x+t)-P(x)$. Applying this operation $s+1$ times annihilates
every polynomial of degree at most $s$. We can therefore fix the
coefficient of $x^{s+1}$ to exclude length $s+2$ while varying the
coefficient of $x^s$ to control uniformity. At alternate stages we
omit the term of degree $s+1$ to constrain the steps of length $s+1$.

\begin{definition}[Nested supports]\label{con:mask}
Fix an integer $s\ge2$, $J=[1/4,3/4]$ and a smooth probability density $p_0$ supported in the interior of $J$. For $j\ge1$, put $\rho_j=2^{-j-3}$ and choose a smooth nonnegative $1$-periodic function $w_j$ of mean one supported where $\dist(y,\Z)\le\rho_j$. Such a function is obtained by periodising a smooth probability density supported on $(-\rho_j,\rho_j)$. For strictly increasing positive integers $N_j$ set
\[
 \begin{aligned}
 P_j(x)&=N_jx^s-b_j\frac{x^{s+1}}{(s+1)!},
 & b_j&=\begin{cases}1&j\text{ odd},\\0&j\text{ even},\end{cases}\\
 p_j(x)&=p_{j-1}(x)w_j(P_j(x)),
 & u_j&=p_j-p_{j-1}.
 \end{aligned}
\]
Write $K=\bigcap_{j\ge0}\supp p_j$. At stage $j$, constants with subscript $j$ may depend on $p_{j-1}$ and $w_j$, but are independent of $N=N_j$.
\end{definition}

On $K$, each $P_j$ is close to an integer. Taking differences of
order $\deg P_j$ eliminates the starting point of a progression.

\begin{lemma}[Restrictions on the step]\label{lem:avoid}
For every choice of the $N_j$,
\[
 D_{s+2}(K)=\varnothing,\qquad |D_{s+1}(K)|=0 .
\]
\end{lemma}

\begin{proof}
We use the odd stages to exclude length $s+2$ and the even stages
to bound the measure of $D_{s+1}(K)$. At every $x\in K$,
$\dist(P_j(x),\Z)\le\rho_j$, since the support of $p_j$ lies in
this closed set. Each forward difference of step $t$ lowers the
degree of a nonconstant polynomial by one and multiplies its leading
coefficient by the degree times $t$, by the binomial formula.

If $t\in D_{s+2}(K)$, choose $x$ with $x+at\in K$ for
$a=0,\ldots,s+1$. For odd $j$ the $(s+1)$st forward difference is
\[
 \sum_{a=0}^{s+1}(-1)^{s+1-a}\binom{s+1}{a}P_j(x+at)=-t^{s+1}.
\]
Replacing each value of $P_j$ by a nearest integer changes the sum
by at most $2^{s+1}\rho_j$, the sum of the binomial coefficients
times $\rho_j$. Thus $\dist(t^{s+1},\Z)\le2^{s+1}\rho_j$ for all
odd $j$. Letting $j\to\infty$ forces $t^{s+1}\in\Z$, whereas
$0<t\le |J|/(s+1)<1$.

For $t\in D_{s+1}(K)$ and even $j$, the $s$th difference gives
$\dist(s!N_jt^s,\Z)\le2^s\rho_j$. The allowed $y=t^s$ in $[0,1]$ have measure at most $2^{s+1}\rho_j$ since $s!N_j$ is an integer. Indeed, multiplication by $s!N_j$ modulo one preserves Lebesgue
measure on $[0,1]$, as one sees by splitting the interval into
$s!N_j$ equal pieces. Since $\rho_j\to0$, the intersection of the
allowed sets over even $j$ is null. The inverse $y\mapsto y^{1/s}$
is Lipschitz on each $[1/m,1]$, $m\ge1$, and these intervals cover
$(0,1]$. The allowed positive steps therefore form a null set.
\end{proof}

The restrictions leave $N_j$ free. To control $U^s$ as $N_j$ grows,
we need to sum estimates for the Fourier modes of $w_j-1$.

\begin{lemma}[Cube inequality]\label{lem:triangle}
For $s\ge1$, $\U{\,\cdot\,}{s}$ is a translation-invariant seminorm on $C_c(\R;\mathbb C)$.
\end{lemma}

\begin{proof}
We establish a multilinear bound from which the triangle inequality
follows. Let $\mathcal C$ denote conjugation, $Q=\{0,1\}^s$ and
$|\omega|=\sum_i\omega_i$. For $g_\omega\in C_c(\R;\mathbb C)$ put
\[
 \Lambda((g_\omega))=\int_{\R^{s+1}}\prod_{\omega\in Q}
 \mathcal C^{|\omega|}g_\omega(x+\omega\cdot h)\dx\dd h.
\]
The factors at the origin and the unit vectors bound $x$ and each
$h_i$ on the support. If all $g_\omega=g$, the integral equals
$\U g s^{2^s}$. Indeed for $s=1$ this is
$\int g(x)\overline{g(x+h)}\dx\dd h=|\int g|^2$.
If the identity holds in dimension $s-1$ for all functions, pair
vertices differing in the last coordinate and apply the identity
to $\delta_{h_s}g$. Integration in $h_s$ gives the defining recursion.

Fix a coordinate $i$ and write $h'$ for the remaining shifts.
Use $x$ and $y=x+h_i$ as independent integration variables.
For $b=0,1$ write
\[
 F_b(h')=\int_\R\prod_{\omega:\,\omega_i=b}
 \mathcal C^{|\omega|-b}g_\omega(u+\omega'\cdot h')\dd u,
\]
where $\omega'$ omits coordinate $i$. For $s=1$ the empty set of shifts carries unit mass. Then
$\Lambda=\int F_0(h')\overline{F_1(h')}\dd h'$.
Cauchy--Schwarz gives $|\Lambda|^2\le\prod_{b=0}^1\int|F_b|^2$.
Expanding each square gives the cube with both faces filled by
the functions of face $b$. Repeating this bound for coordinates
$1,\ldots,s$ duplicates each chosen face in turn. After $s$ steps
the $2^s$ cubes are constant in their vertex labels, one for each
original vertex. Thus
\[
 |\Lambda|^{2^s}\le\prod_{\omega\in Q}\U{g_\omega}s^{2^s}.
\]
Expand the cube of $g+v$. Applying this bound to each term gives
$\U{g+v}s^{2^s}\le(\U g s+\U v s)^{2^s}$ by the binomial theorem.
Absolute homogeneity follows by taking a scalar out of each factor,
and translation invariance by translating $x$.
\end{proof}

\goodbreak
The triangle inequality lets us treat each Fourier mode separately.

\begin{lemma}[Monomial phase]\label{lem:phase}
Let $s\ge2$ and $J=[1/4,3/4]$. For $v\in C_c^1(\R;\mathbb C)$ supported in $J$, $\lambda\in\R$ with $|\lambda|\ge1$ and $0<a<2^{-s}$,
\[
 \U{v(x)\e(\lambda x^s)}s\lesssim_{s,a}\norm v_{C^1}|\lambda|^{-a}.
\]
\end{lemma}

\begin{proof}
We obtain decay by integrating in one shift. Put
$\norm v_{C^1}=\norm v_\infty+\norm{v'}_\infty$.
Successive finite differences give the phase in the cube integral
\[
 \lambda\sum_{\omega\in\{0,1\}^s}(-1)^{|\omega|}(x+\omega\cdot h)^s
 =(-1)^s s!\lambda h_1\cdots h_s .
\]
On the support, $x\in J$ and $|h_i|\le1/2$. The product of the $2^s$ amplitudes and its $h_s$-derivative
are bounded by $2^s\norm v_{C^1}^{2^s}$ by the product rule.
The trivial estimate in $h_s$ applies for all shifts. When
$h_1\cdots h_{s-1}\ne0$, integrate by parts in $h_s$ using the
constant phase derivative $(-1)^s s!\lambda h_1\cdots h_{s-1}$.
Compact support removes the boundary term. The better bound is
\[
 C_s\norm v_{C^1}^{2^s}\min\{1,|\lambda h_1\cdots h_{s-1}|^{-1}\}.
\]
Here the minimum is one if $h_1\cdots h_{s-1}=0$. For $u>0$,
$\min(1,u^{-1})\le u^{-2^sa}$ since $0<2^sa<1$.
Integration in $x,h_1,\ldots,h_{s-1}$ gives
\[
 \U{v(x)\e(\lambda x^s)}s^{2^s}
 \lesssim_s \norm v_{C^1}^{2^s}|\lambda|^{-2^sa}
 \left(\int_{-1/2}^{1/2}|h|^{-2^sa}\dd h\right)^{s-1}.
\]
Since $2^sa<1$ the integral is finite. Taking the $2^s$th root gives
the asserted decay.
\end{proof}

\section{Choice of frequencies}\label{sec:choice}

Each frequency $N_j$ must work at every smoothing scale $2^{-n}$.
At scales coarser than $N_j^{-1}$, Lemma~\ref{lem:phase} controls
the oscillatory terms in $u_j$. At finer scales the two smoothings
nearly agree, and we use $u'_j$ to bound their difference. Combining
these estimates lets us choose $N_j$ once for all $n$.

\begin{lemma}[Simultaneous estimates]\label{lem:choose}
Fix $s\ge2$, $0<\sigma<2^{-s}$ and $0<\eta<1$. Set $\alpha_j=1-\eta/(j+1)$ and $\beta_j=1-1/(j+1)$. In Definition~\ref{con:mask} one can choose the $N_j$ so that for every $j\ge1$ and every interval $I$ of the indicated length,
\begin{align}
 \left|\int_I u_j\right|&\le\rho_j|I|^{\alpha_j} &&(0<|I|\le1),\label{eq:masschoice}\\
 |\widehat u_j(\xi)|&\le\rho_j(1+|\xi|)^{-\beta_j/2} &&(\xi\in\R),\label{eq:fourierchoice}\\
 \U{\Delta_n(u_j\dx)}{s}&\le\rho_j2^{-\sigma n} &&(n\ge1).\label{eq:unifchoice}
\end{align}
\end{lemma}

\begin{proof}
Set $N_0=1$. Fix $j\ge1$ and suppose the frequencies through
$N_{j-1}$ have been chosen so that all three estimates hold at the
preceding stages. At $j=1$ there are no preceding conditions.
Now $p_{j-1}$ and $w_j$ are fixed. We show that every sufficiently
large integer $N=N_j>N_{j-1}$ works simultaneously for all
$I,\xi,n$.

\smallskip
\noindent\emph{Interval and Fourier estimates.}
Since $w_j$ is smooth of mean one, write
$w_j(y)-1=\sum_{\ell\ne0}c_\ell\e(\ell y)$, with
$\sum_{\ell\ne0}|c_\ell||\ell|^m<\infty$ for every integer $m\ge0$
by repeated integration by parts. We claim that for every interval $I$,
\begin{equation}\label{eq:freq}
 \left|\int_I u_j(x)\e(-\xi x)\dx\right|
 \lesssim_j (N+|\xi|)^{-1/2}.
\end{equation}
For one mode put $F(x)=\ell P_j(x)-\xi x$ and $L=|\ell|N$.
On $J=[1/4,3/4]$, the term of $P_j''$ proportional to $N$ is
$s(s-1)Nx^{s-2}$ and the other term is bounded independently of $N$.
Thus $|F''|\gtrsim_s L$ and $|\ell P_j'|\le C_s L$ for large $N$.
In particular $F'$ is monotone.

On any subinterval of $I\cap J$ where $|F'|\ge R>0$, integrate
$p_{j-1}\e(F)$ by parts using $(\e(F))'=2\pi iF'\e(F)$.
The two endpoint terms and the term containing $p_{j-1}'$ cost
$O_j(R^{-1})$. The term containing $(1/F')'$ has the same bound
because $1/F'$ is monotone with variation at most $2/R$.
If $|\xi|\le 2C_s L$, the set $|F'|<\sqrt L$ has length
$O_s(L^{-1/2})$ by the lower bound for $|F''|$.
Use the supremum bound for $p_{j-1}$ there and take $R=\sqrt L$
on the at most two remaining intervals. The resulting bound
$O_j(L^{-1/2})$ is $O_j((N+|\xi|)^{-1/2})$.
If $|\xi|>2C_s L$, take $R=|\xi|/2$ throughout $I\cap J$.
The bound $O_j(|\xi|^{-1})$ also suffices. Summing with weights
$|c_\ell|$ proves \eqref{eq:freq}.

At $\xi=0$, combine \eqref{eq:freq} with
$\norm{u_j}_\infty\le\norm{p_{j-1}}_\infty\norm{w_j-1}_\infty$.
For $a,b>0$ and $0<\alpha<1$, the inequality $\min(a,b)\le a^\alpha b^{1-\alpha}$ gives
\[
 \left|\int_I u_j\right|\lesssim_j
 |I|^{\alpha_j}N^{-(1-\alpha_j)/2}.
\]
Taking $I=J$ in \eqref{eq:freq} and using
$N+|\xi|\ge N^{1-\beta_j}(1+|\xi|)^{\beta_j}$ gives
\[
 (1+|\xi|)^{\beta_j/2}|\widehat u_j(\xi)|
 \lesssim_j N^{-(1-\beta_j)/2}.
\]

\smallskip
\noindent\emph{Uniformity at every scale.}
Choose $\sigma<a<2^{-s}$. We first show that
\begin{equation}\label{eq:cube}
 \U{u_j}s+N^{-1}\U{u'_j}s\lesssim_{j,a} N^{-a}.
\end{equation}
For the $\ell$th mode, factor the oscillation of highest frequency as
\[
 p_{j-1}(x)\e(\ell P_j(x))=v(x)\e(\ell Nx^s),\qquad
 v(x)=p_{j-1}(x)\e\left(-\frac{\ell b_jx^{s+1}}{(s+1)!}\right).
\]
For $u'_j/N$ the amplitude becomes
$v'/N+2\pi i\ell sx^{s-1}v$. Both amplitudes are supported in $J$,
and the product rule bounds their $C^1$ norms by
$C_j(1+|\ell|)^2$ for $N\ge1$. Apply Lemma~\ref{lem:phase} with
$\lambda=\ell N$ and sum using Lemma~\ref{lem:triangle}.
The summability of $|c_\ell|(1+|\ell|)^2$ justifies the sums.
Indeed, uniform convergence on a common compact support implies
convergence in $U^s$ by the cube integral and the triangle inequality.

For smooth compactly supported $g$, the convolution $\phi_n*g$
is an average of translates. Translation invariance and the triangle
inequality give
\[
 \U{\phi_n*g}s\le\U g s,\qquad
 \U{\phi_n*g-g}s\le 2^{-n-2}\U{g'}s .
\]
For the second bound write $g(x-y)-g(x)=-y\int_0^1g'(x-uy)\dd u$
and use $|y|\le2^{-n-2}$ on $\supp\phi_n$. The bounds pass from
Riemann sums to the integrals by uniform convergence on a common
compact support. Applying both estimates at $n$ and $n-1$ gives
\[
 \U{\Delta_n(u_j\dx)}s
 \le\min\{2\U{u_j}s,\tfrac34\,2^{-n}\U{u'_j}s\}.
\]
Since $0<\sigma<1$, we have $\min(1,u)\le u^\sigma$ for $u\ge0$.
Thus \eqref{eq:cube} gives
\[
 2^{\sigma n}\U{\Delta_n(u_j\dx)}s
 \lesssim_{j,a} N^{-a}2^{\sigma n}\min(1,N2^{-n})\le N^{\sigma-a}.
\]

The powers $-(1-\alpha_j)/2$, $-(1-\beta_j)/2$ and $\sigma-a$
are all negative. Choose $N_j>N_{j-1}$ large enough that each power
of $N_j$ times its constant is at most $\rho_j$. The earlier
estimates are unchanged, which completes the induction.
\end{proof}

Summability of the errors $\rho_j$ lets us pass to a single measure
while keeping the two constants independent of $\eps$.

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]\phantomsection\label{proof:sharp}
Fix $s\ge2$ and $0<\sigma<2^{-s}$. We first choose the constants,
then construct a measure for each $\eps$ and finally establish the
two assertions about its step sets. Fix $p_0$ as in
Definition~\ref{con:mask} and take
\[
 A=\tfrac87(\norm{p_0}_\infty+1),\qquad
 B=\tfrac87(\U{p_0'}s+1).
\]
For $0<\eps<1$ let $\eta=\min(\eps,\eps_0)$, where $\eps_0$ comes
from Lemma~\ref{lem:positive} for these $A,B$. Choose the frequencies
by Lemma~\ref{lem:choose} with this $\eta$.

\smallskip
\noindent\emph{The limiting measure.}
The identity $p_j=p_0+\sum_{l=1}^j u_l$ and \eqref{eq:masschoice}
on $J$ imply $7/8\le\int p_j\le9/8$, since $\sum_{l\ge1}\rho_l=1/8$.
The measures $p_j\dx$ are nonnegative and supported on the compact
interval $J$. Take a weak subsequential limit $\lambda$ and put
$\mu=\lambda/\lambda(J)$. Testing against $1$ gives
$\lambda(J)\ge7/8$. For each fixed $l$ all $p_j$ with $j\ge l$
vanish off $\supp p_l$. The open complement has zero $\lambda$-mass
by weak convergence. Thus $E=\supp\mu\subset K$.

For an open interval $I$ of length at most one, $\alpha_l\ge1-\eta$
and \eqref{eq:masschoice} give
\[
 \int_I p_j\le \norm{p_0}_\infty|I|
      +\sum_{l=1}^j\rho_l |I|^{\alpha_l}
 \le(\norm{p_0}_\infty+1)|I|^{1-\eta}.
\]
The open-set inequality for weak convergence and the normalisation
give $\mu(I)\le A|I|^{1-\eta}$. Enlarge intervals of length less
than one to open intervals and take decreasing lengths. For lengths
at least one use $\mu(I)\le1$. Since $\eta\le\eps$, \eqref{F}
holds with both $\eta$ and $\eps$.

\smallskip
\noindent\emph{Uniformity and Fourier decay.}
For each fixed $n$, weak convergence gives pointwise convergence
of $\phi_n*p_j$ to $\phi_n*\lambda$ along the subsequence.
The uniform mass bound and uniform continuity of $\phi_n$ give
equicontinuity. All convolutions are supported in $[-2,2]$.
A finite net on this interval therefore gives uniform convergence,
hence convergence in $U^s$ by the cube formula.
Apply the increment estimate for smooth functions in the proof of
Lemma~\ref{lem:choose} to $p_0$ and sum \eqref{eq:unifchoice} to get
\[
 \U{\Delta_n\mu}s
 \le\tfrac87\left(\tfrac34\,2^{-n}\U{p_0'}s+
             \sum_{l\ge1}\rho_l2^{-\sigma n}\right)
 \le B2^{-\sigma n}.
\]
Here $\sigma<1$. For any $0<\beta<1$, choose $l_0$ so that
$\beta_l\ge\beta$ for $l\ge l_0$. The finite initial sum
$p_{l_0-1}$ is smooth and compactly supported, so one integration
by parts gives Fourier decay $O_{l_0}((1+|\xi|)^{-1})$.
Sum \eqref{eq:fourierchoice} for $l\ge l_0$ and pass to the limit
against $\e(-\xi x)$. Dividing by $\lambda(J)$ proves the asserted
decay of $\widehat\mu$.

\smallskip
\noindent\emph{Step sets.}
Since $E\subset K$, Lemma~\ref{lem:avoid} excludes length $s+2$
and gives $|D_{s+1}(E)|=0$. To obtain full dimension, first apply
Lemma~\ref{lem:positive} with exponent loss $\eta\le\eps_0$.
The proof of Theorem~\ref{thm:positive} gives a nonzero weak limit
$\nu$ along a subsequence of $V_m(t)\dt$, supported on
$D_{s+1}(E)\cup(-D_{s+1}(E))\cup\{0\}$.

Fix $0<\tau<\min(1,\sigma/(2s))$. Choose $l_1$ so that
$\alpha_l\ge1-\tau$ for $l\ge l_1$. For $|I|\le1$, bound the
initial density by $\norm{p_{l_1-1}}_\infty$ and sum
\eqref{eq:masschoice} from $l_1$ onwards. The same open-interval
limit gives \eqref{F} with loss $\tau$ and constant
$A_\tau=\tfrac87(\norm{p_{l_1-1}}_\infty+1)$.
Positivity of $\nu$ was obtained before introducing $A_\tau$.
With \eqref{F} and \eqref{G} established, the remaining condition in Lemma~\ref{lem:local} is $s\tau\le\sigma/2$. Hence the
same $\nu$ satisfies $\nu(B(z,r))\lesssim_\tau r^{1-s\tau/\sigma}$
for $0<r\le1$. The covering and reflection argument of
Theorem~\ref{thm:positive} yields
$\dimH D_{s+1}(E)\ge1-s\tau/\sigma$. Letting $\tau\downarrow0$
gives dimension one because $D_{s+1}(E)\subset\R$.
\end{proof}

\section{The decay exponent}\label{sec:rate}

The construction in Section~\ref{sec:choice} requires an exponent $a$
strictly between $\sigma$ and $2^{-s}$. The next theorem explains
why faster decay rules out such examples. When $\sigma>2^{-s}$, the
dyadic increments are summable in $L^2$, so the support has positive
Lebesgue measure and Example~\ref{ex:positive} applies.

\begin{theorem}[Fast decay]\label{prop:fast}
Let $s\ge2$ be an integer and let $\mu$ be a probability measure on $[0,1]$. If \eqref{G} holds with $\sigma>2^{-s}$, then $\mu$ has an $L^2(\R)$ density. In particular, for each integer $k\ge2$ there exists $r_k>0$ such that $(0,r_k)\subset D_k(\supp\mu)$.
\end{theorem}

\begin{proof}
We prove that $\sum_{n\ge1}\norm{\Delta_n\mu}_2<\infty$.
The first step bounds the $L^2$ norm after smoothing in terms
of $U^s$ before smoothing.

For a real continuous $g$ supported on $[-2,2]$ put
$R_g(h)=\int g(x)g(x+h)\dx$ and $p=2^{s-1}$. We claim that
\begin{equation}\label{eq:corr}
 \norm{R_g}_p\lesssim_s\U g s^2 .
\end{equation}
First we prove $|\int v|\lesssim_d\U v d$ for every integer $d\ge1$
and every real continuous $v$ supported on $[-2,2]$.
The assertion for $d=1$ is the definition. Assume the assertion
at order $d$ for all such $v$. Each $\delta_hv$ satisfies the same
support and continuity assumptions, and $R_v(h)=0$ for $|h|>4$.
Fubini's theorem, the induction hypothesis and H\"older's inequality
with exponent $2^d$ give
\[
 \left|\int v\right|^2
 =\int_{-4}^4 R_v(h)\dd h
 \lesssim_d\int_{-4}^4\U{\delta_hv}d\dd h
 \le 8^{1-2^{-d}}\U v{d+1}^2 .
\]
Taking square roots completes the induction. Apply the order $s-1$
bound to $\delta_hg$. Raising to the power $p$ and integrating in
$h$ gives $\norm{R_g}_p^p\lesssim_s\U g s^{2^s}$, proving
\eqref{eq:corr} since $2^s=2p$.

Let $\widetilde\phi_n(x)=\phi_n(-x)$ and $1/p+1/p'=1$.
Expanding the square and integrating first in the convolution
variable gives
\[
 \norm{\phi_n*g}_2^2
 =\int R_g(h)(\phi_n*\widetilde\phi_n)(h)\dd h
 \le\norm{R_g}_p\norm{\phi_n*\widetilde\phi_n}_{p'}.
\]
The second factor equals
$2^{n/p}\norm{\phi_0*\widetilde\phi_0}_{p'}$ by dilation.
Taking square roots and using \eqref{eq:corr} yields
$\norm{\phi_n*g}_2\lesssim_{s,\phi}2^{n/2^s}\U g s$.

For $m>l\ge0$, take $g=f_m-f_l$. By Lemma~\ref{lem:triangle}
and \eqref{G}, $\U g s\le B\sum_{j>l}2^{-\sigma j}
\lesssim_{B,\sigma}2^{-\sigma l}$. For fixed $n$,
$\phi_n*f_m=\phi_m*f_n$ converges uniformly to $f_n$ by uniform
continuity of $f_n$ and shrinking support of $\phi_m$. All these
functions have a common compact support, so convergence holds in
$L^2$. Letting $m\to\infty$ gives
\[
 \norm{\phi_n*(\mu-f_l\dx)}_2\lesssim 2^{n/2^s-\sigma l}.
\]
The two double convolutions cancel in
\[
 \Delta_n\mu=\phi_n*(\mu-f_{n-1}\dx)
              -\phi_{n-1}*(\mu-f_n\dx).
\]
Apply the preceding estimate to the pairs $(n,n-1)$ and $(n-1,n)$.
Both terms are $O(2^{-(\sigma-2^{-s})n})$ in $L^2$.
Since $\sigma>2^{-s}$, the series of norms converges.

Thus $f_n$ converges in $L^2$ to a function $f$. For each
$\psi\in C_c(\R)$, Cauchy--Schwarz gives
$\int\psi f_n\to\int\psi f$, while uniform convergence of
$\widetilde\phi_n*\psi$ to $\psi$ gives
$\int\psi f_n\to\int\psi\dd\mu$. Hence $\mu=f\dx$.
The support of $\mu$ has positive Lebesgue measure because $\mu$
has mass one. Example~\ref{ex:positive} gives the claimed interval
of steps for each $k\ge2$.
\end{proof}

At $\sigma=2^{-s}$ the estimate gives only $\norm{\Delta_n\mu}_2=O(1)$.

\begin{remark}[Endpoint]\label{rem:endpoint}
Theorem~\ref{thm:sharp} and Theorem~\ref{prop:fast} leave the case $\sigma=2^{-s}$ undecided.
\end{remark}

For triples, a slower rate suffices. We derive the one used in Corollary~\ref{cor:triples}.

\begin{example}[Three terms]\label{ex:three}
Let $\mu$ be a probability measure on $[0,1]$ satisfying \eqref{F}. Suppose $|\widehat\mu(\xi)|\le C(1+|\xi|)^{-\beta/2}$ for all $\xi\in\R$, where $C\ge1$ and $0<\beta\le1$. Then for every $n\ge1$,
\[
 \U{\Delta_n\mu}2^4=\norm{\widehat{\Delta_n\mu}}_4^4
 \lesssim_\phi AC^2\,2^{-(\beta-\eps)n}.
\]
\end{example}

\begin{proof}
We bound the fourth power of the Fourier $L^4$ norm by the product
of two squared norms. The identity
\[
 \widehat{\Delta_n\mu}(\xi)
  =\bigl(\widehat\phi(2^{-n}\xi)-\widehat\phi(2^{1-n}\xi)\bigr)
       \widehat\mu(\xi)
\]
and $|1-\e(v)|\le\min(2,2\pi|v|)$ bound the multiplier by
$C_\phi\min(1,2^{-n}|\xi|)$. Since $\min(1,u)\le u^{\beta/2}$
for $u\ge0$, the Fourier decay of $\mu$ gives
$\norm{\widehat{\Delta_n\mu}}_\infty\lesssim_\phi C2^{-\beta n/2}$.
Each $f_j$ has integral one. The pointwise estimate in the proof
of Lemma~\ref{lem:tail} uses only \eqref{F}, so
\[
 \norm{\Delta_n\mu}_2^2
 \le\norm{\Delta_n\mu}_1\norm{\Delta_n\mu}_\infty
 \le 4A\norm\phi_\infty 2^{\eps n}.
\]
By Observation~\ref{note:order} and Plancherel,
\[
 \U{\Delta_n\mu}2^4\le
 \norm{\widehat{\Delta_n\mu}}_\infty^2\norm{\Delta_n\mu}_2^2
 \lesssim_\phi AC^2\,2^{-(\beta-\eps)n}.
\]
If $\eps\le\beta/2$, taking fourth roots gives \eqref{G} at
$s=2$ with $\sigma=\beta/8$.
\end{proof}

\goodbreak
The last remark explains why control of $U^1$ alone cannot force a triple.

\begin{remark}[Order one]\label{rem:one}
Since $\int\Delta_n\mu=0$, the $U^1$ bound is automatic. Even with $A$ fixed in \eqref{F}, triples may be absent for arbitrarily small $\eps>0$.
\end{remark}

\begin{proof}
Each $f_n$ has integral one, so $\U{\Delta_n\mu}1=0$.
To exclude triples for every $0<\eps<1$ with one constant $A$,
use Definition~\ref{con:mask} with $P_j(x)=N_jx-x^2/2$ at every
stage. A triple of step $t>0$ in $K$ would give
$\dist(t^2,\Z)\le4\rho_j$ for all $j$ by the second difference
argument of Lemma~\ref{lem:avoid}. This is impossible since $0<t<1$.

It remains to retain the Frostman bound. With the previous choices
fixed and $N_j\ge2$, we have $P_j'(x)\ge N_j-1$ on $J$.
For each nonzero Fourier mode $\ell$ of $w_j-1$, integration by
parts as in Lemma~\ref{lem:choose} with $R=|\ell|(N_j-1)$ bounds
the integral over any interval by $O_j(R^{-1})$ before multiplication
by the Fourier coefficient. Summation gives
$\sup_I|\int_I u_j|\lesssim_j N_j^{-1}$. Combining with
$|\int_I u_j|\lesssim_j |I|$ gives a bound
$C_j |I|^{\alpha_j}N_j^{-(1-\alpha_j)}$ for
$\alpha_j=1-\eps/(j+1)$. Choose each $N_j$ large enough that
$C_jN_j^{-(1-\alpha_j)}\le\rho_j$.
The mass and interval estimates in the proof of
Theorem~\ref{thm:sharp} use only \eqref{eq:masschoice} and nested
supports. They give a probability measure supported on $K$ satisfying
\eqref{F} with $A=\tfrac87(\norm{p_0}_\infty+1)$ for every choice of
$\eps$ above.
\end{proof}

\end{document}